\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Proper learning of decision trees from ordered diagrams and membership queries},
  pdfauthor={Zhenyu Sun}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\err}{\operatorname{err}}
\newcommand{\Sens}{\operatorname{Sens}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\bits}{\{0,1\}}
\newcommand{\rg}{\textup{RGCH}}
\newcommand{\gc}{\textup{Grid Clique}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}

\title{Proper learning of decision trees from\\ordered diagrams and membership queries}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
An ordered binary decision diagram gives the exact error of any proposed decision tree under the uniform distribution. We study the cost of finding such a tree. Write $s=2^D$ for the leaf budget of the target. For fixed rational $0<a,b<1$ with $a+b>1$, we give a reduction from $k\times k$ Grid Clique in which the learner receives an exact diagram with at most $2^{D^b}$ nodes on at most $D^{1+a}$ variables. At error $2^{-\floor{D^a}}$ or $1/s$, the randomized grid-clique hypothesis rules out time $2^{o(D\log D)}$, even if the output may exceed $s$ leaves. A search over partial assignments takes $2^{O(D\log D)}$ time and returns at most $s$ leaves.

We adapt Wang's covering construction by partitioning the markers into $g$ groups. Once a marker and its comparisons with earlier markers have been processed, at most one $w$-bit term identifier survives in its group. For the covering instances and grouping used in the reduction, we choose identifiers for which the smallest exact diagram over all variable orders has $2^{\Theta(gw)}$ nodes.

We also give a polynomial-time learner using only nonadaptive membership queries. Put $d=\ceil{\log_2(4s/\epsilon)}$. It suffices that the coordinates above each internal node of depth less than $d$ be covered by the domains of a constant number of partial assignments, each with sum of reciprocal conditional sensitivities $O(d)$. The learner returns at most $s$ leaves.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}\label{intro}

A decision tree partitions the Boolean cube into subcubes. To check the error of a proposed tree, one needs only the fraction of ones of the target on each of these subcubes. An ordered binary decision diagram for the target supplies all these fractions in polynomial time. The difficulty in producing a tree is to decide which subcubes to examine.

Blanc, Lange, Qiao and Tan \cite[Open Problem~1]{question} ask for a polynomial-time algorithm that learns a decision tree from membership queries and returns an explicit tree. Kushilevitz and Mansour \cite{km} gave a polynomial-time Fourier predictor. At fixed accuracy, Blanc et al.\ \cite{blqt} obtained an almost-polynomial-time algorithm that returns a tree.

Wang \cite[Theorem~1.1 and \S2.6]{wang} showed that a polynomial-time proper learner would solve $k\times k$ Grid Clique in randomized time $2^{O(k)}$. The reduction allows the learner to inspect a disjunctive normal form for the target. Its terms can overlap, so their probabilities need not add to the fraction of ones on a subcube. We show that the implication holds even when the learner receives an exact ordered diagram and can compute this fraction on any subcube it chooses.

\subsection{The cost of returning a tree}

Write $[n]=\{1,\ldots,n\}$. Let $f:\bits^n\to\bits$ and take $X$ uniform on $\bits^n$. A membership query at $x$ returns $f(x)$. A tree tests one bit per internal node and has Boolean leaf labels. We count leaves and suppress repeated tests on a path. Given a bound $s$ on the target tree size, a proper learner must return a tree $H$ with $\err_f(H):=\Pr[H(X)\ne f(X)]\le\epsilon$. We require success probability at least $2/3$ unless otherwise specified. The output may exceed $s$ leaves. Time includes writing the tree without shared subtrees.

An ordered binary decision diagram (OBDD) is an acyclic binary branching program whose paths read subsequences of a common variable order and may share continuations. We count all nodes, including the two Boolean terminals. All logarithms except $\ln$ are binary.

In \gc, the vertices of a graph are $[k]\times[k]$. A solution selects one vertex in each row, with all selected vertices pairwise adjacent. Columns may repeat. We use the \emph{randomized grid-clique hypothesis} (\rg) as formulated by Wang \cite{wang}. It rules out a randomized algorithm running in time $2^{o(k\log k)}$ that accepts each yes-instance with probability at least $2/3$ and never accepts a no-instance. Running times throughout are worst-case bounds with an enforceable clock, so a simulation can stop even when the target violates the promise. Accuracy and confidence parameters are given as binary rationals. We allow polynomial time for arithmetic on their encodings.

\begin{theorem}\label{main}
Fix rational numbers $0<a,b<1$ with $a+b>1$. Let $D$ be a positive integer and $s=2^D$. Consider targets admitting a tree with at most $s$ leaves, with the additional input of any exact OBDD of size $N$ satisfying
\begin{equation}\label{range}
 n\le D^{1+a},\qquad N\le 2^{D^b}.
\end{equation}
For either choice $\epsilon=2^{-\floor{D^a}}$ or $\epsilon=1/s$, the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item A proper learner running in time $\poly(n,s,1/\epsilon,N)$ would imply a randomized $2^{O(k)}$-time search algorithm for \gc\ with one-sided error.
\item Under \rg, no proper learner runs in time $2^{o(D\log D)}$ on this range.
\item A deterministic algorithm using the diagram returns a tree with at most $s$ leaves and error at most $\epsilon$ in time $2^{O(D\log D)}$. With uniform labeled examples alone the same time bound holds with success probability at least $2/3$.
\end{enumerate}
\end{theorem}

For instance, $a=b=3/5$ gives a diagram of size $s^{o(1)}$ and allows error much larger than $1/s$. Choosing $a$ sufficiently close to one allows arbitrarily small $b>0$. A learner using only membership queries could ignore the diagram. Conversely, the diagram can answer every membership query, so the lower bound also concerns conversion between two explicit representations.

\subsection{Two uses of a path}

On the instances in the reduction, a short path to a zero leaf can certify a cover of a finite family of sets. Conversely, knowing a cover gives a small exact tree. The key resource in constructing the diagram without a cover is the number of groups into which the ground set is divided. Small groups keep the terms narrow, which allows a larger error in the extraction argument. Large groups leave fewer identifiers for the diagram to remember. This tradeoff gives the condition $a+b>1$.

Section~\ref{gadget} relates cover size to tree size by refining the zero-leaf estimate of Wang \cite[Lemma~2.1]{wang}. Sections~\ref{tensor} and~\ref{decoding} adapt the line construction and seed argument of \cite[Appendix~C]{wang} to produce a gap in cover size. Section~\ref{parameters} puts the bounds together and shows, for the chosen encoding, how much space an arbitrary variable order must use. This last estimate is specific to the constructed functions.

For the algorithmic direction, suppose one can list a modest collection of partial assignments containing the paths to the internal nodes of a good tree. Dynamic programming then finds such a tree, as recalled in Section~\ref{fit}. In Section~\ref{positive} we generate the list by looking at the coordinates on which the target changes when one bit is flipped. For a partial assignment $\sigma$ on $A\subseteq[n]$, put
\begin{equation}\label{sense}
 q_i(\sigma)=\Pr[f(X)\ne f(X^{\oplus i})\mid X_A=\sigma],
 \qquad J(\sigma)=\sum_{i\in A}\frac{1}{q_i(\sigma)}.
\end{equation}
In this probability we flip bit $i$ \emph{after} conditioning, even when $i\in A$. A zero denominator gives $+\infty$. We set $J(\varnothing)=0$.

\begin{theorem}\label{positive-thm}
Let $0<\epsilon,\delta<1$ and $d=\ceil{\log(4s/\epsilon)}$. Fix integers $p\ge1$ and $L\ge d$. Suppose $f$ has a tree with at most $s$ leaves such that, for each internal node of depth less than $d$, the coordinates tested strictly above it lie in the union of at most $p$ domains $\dom\sigma_j$ with $J(\sigma_j)\le L$. A learner given these bounds uses nonadaptive membership queries and time
\[
 2^{O(pL)}\poly\bigl(n,s,1/\epsilon,\log(1/\delta)\bigr)
\]
to return a tree with at most $s$ leaves and error at most $\epsilon$ with probability at least $1-\delta$.
\end{theorem}

For fixed $p$ and $L=O(d)$ the time is polynomial. The assignments may depend on the node. Their signs can disagree with the path and with one another. Theorem~\ref{budget} gives a bound in terms of their individual costs.

The freedom to combine domains already matters for the function $\bigvee_{i=1}^m(x_i\wedge y_i)$. Fixing all the $x_i$ to zero makes each of them sensitive with probability $1/2$. Together with the analogous assignment on the $y_i$ this covers every path. For $m\ge3$, every exact tree has a shallow node at which one domain of finite cost is insufficient (Proposition~\ref{two-domains}).

\section{Covers, trees and ordered diagrams}\label{gadget}

Let $A_1,\ldots,A_M$ be nonempty subsets of a set of $t$ markers, with $M\ge1$. A \emph{cover} is a set of markers meeting every $A_e$. Write $\tau$ for its minimum size. We construct a function $F$ for which $\tau$ controls the logarithm of the number of leaves needed to approximate $F$. The comparison rule and the tournament below come from Wang \cite[\S2.4 and Appendix~D.1]{wang}. We store a full identifier at each active marker. This permits a fixed order of evaluation.

Partition the markers into $g$ groups of size at most $B$ and fix an order in each group. Choose distinct binary strings $C_e$ of length $w$ for $e\in[M]$, where $2^w\ge8M$. A marker has a private register of $w$ bits. Every unordered pair in the same group has a comparison bit naming the winner. The bits are independent input coordinates. The comparisons need not be transitive.

In term $G_e$, call the markers in $A_e$ active. Each active register must equal $C_e$. In comparisons with an inactive marker, the active marker must win. Between two active markers the earlier one must win. A comparison of two inactive markers is free. These rules prescribe a consistent conjunction. Put
\[
 F=\bigvee_{e=1}^M G_e,\qquad r=\max_e|A_e|,\qquad W=r(B+w).
\]
A marker is incident to at most $B-1$ comparisons, and every term fixes a whole register. Consequently
\begin{equation}\label{gates}
 n\le t(B+w),\qquad \operatorname{width}(G_e)\le W,\qquad
 \pi:=\Pr[F(X)=1]\le M2^{-w}\le 1/8.
\end{equation}

\subsection{A cover and a zero leaf}

\begin{lemma}\label{comp}
If a cover of size $P$ exists, $F$ has an exact tree with leaf count at most
\[
 2^{P+gw}(W+1)^g .
\]
\end{lemma}

\begin{proof}
In each group run a knockout tournament on the members of the cover, skipping empty tournaments. Compare the current winner with the next competitor until only one remains. If $G_e$ holds, some group has an active competitor. Its winner must be active, since the last active competitor can never lose to an inactive one. The winners' registers therefore include the identifier of every true term.

The tournaments and register reads use at most $P+gw$ tests along any path. Discard invalid identifiers and test the reported terms one at a time. Stop each conjunction at its first failed literal and return one as soon as a conjunction passes. Each test of a term has at most $W+1$ leaves. Attaching a separate copy at each continuing leaf multiplies the number of leaves by at most $W+1$. At most $g$ terms are tested.
\end{proof}

For the converse, a zero leaf is useful if its path contradicts every term. A single conflicting bit can account for many terms. For example, if $v$ loses to $u$, then every term requiring $v$ to beat $u$ has $v$ active. Thus the observed loser alone accounts for all these conflicts.

\begin{lemma}\label{path}
For a tree $H$ with $S$ leaves, the useful zero leaves have total mass at least
\begin{equation}\label{zero-mass}
 1-\pi-2^W\err_F(H).
\end{equation}
In particular,
\[
 S\ge 2^\tau\bigl(1-\pi-2^W\err_F(H)\bigr).
\]
If $\err_F(H)\le2^{-W-3}$, a cover of size at most $\ceil{\log S}$ can be found in time polynomial in $n,M,t,S$.
\end{lemma}

\begin{proof}
Write $e_+$ and $e_-$ for the probabilities of a false positive and a false negative. The mass labeled one is $\pi-e_-+e_+$. On a zero leaf compatible with some term, that term holds with conditional probability at least $2^{-W}$, because at most $W$ free bits remain prescribed. Such leaves have total mass at most $2^W e_-$. Adding the two bounds gives \eqref{zero-mass}.

Charge a register bit to its owner and a comparison to the observed loser. Whenever a bit contradicts $G_e$, its charge lies in $A_e$. Thus the charges on a useful path form a cover and the path has length at least $\tau$. Its mass is at most $2^{-\tau}$, proving the size bound. At the stated error the useful leaves have mass at least $3/4$. All leaves strictly deeper than $\ceil{\log S}$ together have mass at most $S2^{-\ceil{\log S}-1}\le1/2$. Scanning the short zero paths for conflicts therefore finds the desired cover.
\end{proof}

\subsection{An ordered scan without a cover}

The tournament uses a cover to decide which comparisons to make. To dispense with the cover, read all comparisons in a fixed order. Within a group, only one identifier need be remembered between successive markers.

\begin{lemma}\label{scan}
Given the sets and identifiers, one can construct an exact OBDD for $F$ with at most $n2^{O(gw)}+2$ nodes in time $\poly(n,M,t)2^{O(gw)}$.
\end{lemma}

\begin{proof}
Process the groups in turn. On a prefix $U$ of the current group, let $e$ \emph{survive} if $A_e\cap U\ne\varnothing$ and all register and comparison requirements internal to $U$ hold. Two distinct indices cannot survive. If their active sets meet in $U$, the common register would need two values. If their traces on $U$ are disjoint and nonempty, a comparison across the traces would need two winners.

Read the register of the next marker $v$, then its comparisons with all members of $U$ in order. Only the old survivor and the index in the new register can survive on $U\cup\{v\}$. Indeed, a term first becoming active at $v$ prescribes its register there. Ignore invalid identifiers. For each candidate $e$, check the following conditions.
\begin{itemize}[nosep]
\item If $A_e\cap U\ne\varnothing$, the candidate was the old survivor.
\item If $v\in A_e$, the new register equals $C_e$.
\item The new trace is nonempty and every newly read comparison satisfies the term.
\end{itemize}
These tests are necessary and sufficient. After this step store the unique survivor, or a null symbol. In particular, a term that has already failed in the group cannot reappear when a later register happens to contain its identifier.

Keep the final symbol for each finished group. Accept if some $e$ survives in every group meeting $A_e$. Every $A_e$ meets at least one group, and all conditions of its term are internal to groups. The decision is therefore exact. A partial register, two candidates and their validity flags cost $O(w)$ bits in addition to the completed symbols. The layer of the diagram specifies the scan position. Tabulating the two successors of each reachable state in each layer gives the bounds.
\end{proof}

There is a limit to such compression. Take a maximal family of $u_*$ simultaneously satisfiable terms. Every omitted term conflicts with a bit prescribed by the family. The charges on the prescribed bits also cover the chosen terms, since each fixes a register. These terms use disjoint groups by uniqueness of the survivor. Hence
\begin{equation}\label{tradeoff}
 \tau\le u_*W\le gW.
\end{equation}
In particular, pairwise incompatible terms would force $\tau\le W$.

\section{A covering instance for Grid Clique}\label{tensor}

We encode the $k$ column choices by words on lines. A cover specifies sets of allowed symbols at the positions of these words. A small cover leaves short lists of possible words on most lines. We arrange that every small collection of lists admits a common legal choice.

\begin{proposition}\label{gap}
Fix an integer $h\ge12$. For all sufficiently large $k$ one can construct, in deterministic time $2^{o(k)}$, a covering instance from a graph on $[k]\times[k]$. With
\[
 q=\min\{2^j: j\in\mathbb N,\ 2^j\ge16h k^{1/h}\},\qquad
 U=2^{\floor{(\floor{\log k})^{1/(2h)}}},
\]
it has parameters
\begin{equation}\label{sizes}
 P=\Theta_h(k),\qquad t=Pq,\qquad r=O_h(q^4),\qquad \log(8M)=O_h(q^4).
\end{equation}
Every cover has size at least $P$. A clique gives a cover of size $P$. From any cover of size at most $3PU$ one can recover a clique in deterministic time $2^{o(k)}$.
\end{proposition}

We use Wang's grid and recovery argument \cite[Appendix~C, Sections~C.1--C.2]{wang}. The full identifiers in Section~\ref{gadget} let us require exact membership at every position and impose one total budget on the symbol sets of a line. We give the construction since the distribution of markers among lines will matter for the diagram.

\subsection{Local polynomial data}

Work on the grid $\F_q^h$ with label set $\Gamma=\F_q^h$. The field can be built in time polynomial in $q$ by trying monic binary polynomials of degree $\log q$ and testing irreducibility by trial division. Put
\[
 u=\floor{q/(8h)},\qquad d_0=h(u-1)\le q/8,\qquad
 m=hq^{h-1},\qquad T=2q^2.
\]
Choose $A\subseteq\F_q$ of size $u$ and distinct points $x_1,\ldots,x_k\in A^h$.
There is room since $u^h\ge k$. Identify the columns $[k]$ with distinct labels in $\Gamma$.

A clique assigns a label to each $x_j$. Put zero at the other points of $A^h$. Interpolating each component separately in each variable extends these data to the whole grid, with individual degrees below $u$. Restriction to any affine line has degree at most $d_0$ in each component by the total degree bound.

The $m$ axis-parallel lines will be our objects. A \emph{valid word} on such a line is a list of its $q$ labels, in the order of a fixed enumeration of the free coordinate, with component degrees below $u$. Different valid words agree at fewer than $q/8$ points, since one component of their difference is a nonzero polynomial of degree at most $u-1$.

For a set $J$ of at most $T$ axis-parallel lines, a tuple of valid words is \emph{legal} if it passes three tests.
\begin{enumerate}[nosep]
\item At intersections the words agree. The supplied points are those in the union of the lines of $J$.
\item Through each $x_j$, examine every affine line with at least $d_0+1$ supplied points. The supplied values on it must fit polynomials of degree at most $d_0$ in each component. Evaluation at $x_j$ gives a proposal for row $j$.
\item All proposals for a row must coincide and name a column. Check adjacency for every pair of rows having proposals. A row with no proposal imposes no condition.
\end{enumerate}
Each clique encoding passes these tests. Deleting lines preserves legality, since any interpolation still performed has the same unique answer. For fixed $h$ all tests take polynomial time in $k$. Allowing non-axis directions will let us decode even a data point through which no retained axis-parallel line passes.

\subsection{Short lists from a bound on the number of symbols}

Set
\[
 \ell=16hq,\qquad P=m\ell,\qquad L=U^2,\qquad H=16L.
\]
In particular $L=q^{o(1)}$ and $P=16h^2q^h=\Theta_h(k)$. A \emph{box} is an ordered tuple $(M_i)_{i\in[\ell]}$ of subsets of $[q]$ with $\sum_i |M_i|\le L\ell$. It contains $z\in[q]^\ell$ if $z_i\in M_i$ for all $i$. Distinct tuples count as distinct boxes even when an empty factor makes their sets of contained words empty.

\begin{lemma}\label{box}
One can construct a map $E:\Gamma^q\to[q]^\ell$ in deterministic time $2^{o(k)}$ such that each box contains the images of fewer than $H$ distinct words.
\end{lemma}

\begin{proof}
Each box is specified by at most $L\ell$ of the $q\ell$ position-symbol pairs. The number of boxes is at most $(\mathrm e q/L)^{L\ell}\le q^{2L\ell}$ for large $k$, by the binomial sum bound. A uniform image belongs to a given box with probability
\[
 \prod_{i=1}^\ell \frac{|M_i|}{q}\le (L/q)^\ell\le q^{-\ell/2}.
\]
Assign the images of the $q^{\ell/16}$ words independently. The expected number of boxes together with $H$ distinct words whose images they contain is at most
\[
 q^{2L\ell}\bigl(q^{\ell/16-\ell/2}\bigr)^H=q^{-5L\ell}<1.
\]
Fix one image at a time, minimizing this conditional expectation over all possible images. For each counted event its conditional probability is zero if an assigned image misses the box, and otherwise the box probability raised to the number of unassigned words in the event. Thus exact comparison uses a common denominator $q^{H\ell}$ and polynomial bit lengths. Enumerating the events, words and possible images costs $q^{O(L\ell)}=2^{o(k)}$ operations. The final count is an integer below one.
\end{proof}

\subsection{Forbidden patterns}

For each axis-parallel line $v$ and each position $i\in[\ell]$, introduce the $q$ markers $(v,i,z)$ with $z\in[q]$. A pattern specifies a nonempty set $J$ of at most $T$ lines and a box $(M_{v,i})_{i\in[\ell]}$ on each $v\in J$. Call it \emph{forbidden} if there is no legal tuple $(y_v)_{v\in J}$ with
\[
 E(y_v)_i\in M_{v,i}\qquad (v\in J,\ i\in[\ell]).
\]
For each forbidden pattern $e$ introduce the set
\begin{equation}\label{pattern}
 A_e=\{(v,i,z):v\in J,\ i\in[\ell],\ z\notin M_{v,i}\}.
\end{equation}
The complement in this formula is essential. A cover missing $A_e$ would have all its selected symbols on $J$ inside the given boxes.

Since $L<q$, each line in $J$ contributes a marker to $A_e$. A singleton line with empty symbol sets gives a forbidden pattern, so $M\ge1$. If a cover used fewer than $\ell$ markers on some line, its selected symbols there would form a box with an empty factor. The corresponding singleton pattern would be forbidden and missed. Hence $\tau\ge P$. A clique attains equality by choosing its encoded symbol at every position. Any missed pattern would admit the clique's legal tuple.

There are at most $(m+1)^Tq^{2TL\ell}$ patterns. Testing all word tuples for one pattern costs at most $q^{hqT}\poly(k)$. In particular,
\begin{equation}\label{counts}
 \log(8M)=O_h(TL\ell\log q)=O_h(q^4),\qquad
 r\le T\ell q=O_h(q^4).
\end{equation}
All sets can be written down in $2^{o(k)}$ time. This proves the construction and size assertions of Proposition~\ref{gap}.

\section{Recovering a clique from a cover}\label{decoding}

Take a cover of size at most $3PU$. On each line form the sets of symbols selected by the cover. Discard a line if it has more than $L\ell$ selections. The discarded fraction is at most $3U/L=3/U$. For every remaining line $v$, let $\cL_v$ be the list of valid words whose images fit its box. By Lemma~\ref{box}, $|\cL_v|<H$. The definition of $A_e$ in \eqref{pattern} gives
\begin{equation}\label{local}
 \text{every set of at most $T$ remaining lines admits a legal choice from its lists.}
\end{equation}
Indeed, a failure would give an uncovered forbidden pattern using precisely the selected symbols. In particular every list is nonempty.

The choices promised by \eqref{local} may disagree on common lines. To compare them, we first find a small set of lines, called the seed, on which agreement forces agreement at most grid points. We then choose the seed words once, before specifying which two rows to decode.

\subsection{Values determined by a seed}

Let $S_0$ be a set of remaining lines. A \emph{witness} for a point $x$ is a set of remaining lines that includes $S_0$ and has $x$ in its union, subject to the following requirement. Any two choices from the lists on these lines that are consistent at intersections and agree on $S_0$ must give the same label at $x$. This is a uniqueness condition. Existence of suitable choices will come from \eqref{local}.

\begin{lemma}\label{seed}
Put $c=\ceil{128\log(2H)}$, $\eta=H^2 2^{-c/2}$ and $w_i=1+c+\cdots+c^{i-1}$. In an $i$-dimensional coordinate slice, let $\xi$ be the sum, over its $i$ directions, of the fractions of lines discarded in those directions. There is a seed of at most $c^{i-1}$ lines in the slice such that all but at most a fraction
\begin{equation}\label{bad}
 4^{i-1}\xi+\eta\sum_{j=0}^{i-2}4^j
\end{equation}
of its points have witnesses of size at most $w_i$ in the slice.
\end{lemma}

\begin{proof}
For $i=1$, use the unique line as both seed and witness if available. If it was discarded, use the empty seed and count the whole slice as lost.

Suppose $i>1$. Fixing the first free coordinate gives $q$ parallel slices. Choose seeds and witnesses there by induction. Sample $c$ of these slices uniformly and independently with replacement. Their seeds together contain at most $c^{i-1}$ lines.

A remaining line in the first direction meets every sampled slice. Two distinct words on it agree at a random intersection with probability at most $1/8$. The probability that some pair in its list agrees on at least half the sampled intersections, counted with multiplicity, is at most
\[
 H^2\,2^c(1/8)^{c/2}=\eta.
\]
Set aside such lines. Also set aside lines for which more than a quarter of the sampled intersections lack a witness in their respective smaller slices.

Write $\alpha$ for the discarded fraction in the first direction and $\beta$ for the average fraction of points lacking witnesses in the smaller slices. Averaging over first-direction lines and applying Markov's inequality, the second exclusion costs at most $4\beta$ in expectation. The average of the smaller sums of discarded fractions is $\xi-\alpha$. Hence the expected loss is at most
\[
 \alpha+\eta+4\beta
 \le \alpha+\eta+4\left(4^{i-2}(\xi-\alpha)+\eta\sum_{j=0}^{i-3}4^j\right),
\]
which is bounded by \eqref{bad}. Fix a sample attaining this bound.

For a point on a retained line, take the line itself and, from each sampled slice, the witness of its intersection if available and just the slice seed otherwise. This uses at most $1+cw_{i-1}=w_i$ lines and includes the entire seed. Agreement on the seed forces agreement at no fewer than three quarters of the sampled intersections. The separation test forces the two words on the line to coincide. All its points therefore have the proposed witness.
\end{proof}

\subsection{One assignment for every pair of rows}

\begin{lemma}\label{recover}
A cover of size at most $3PU$ yields a clique in deterministic time $2^{o(k)}$.
\end{lemma}

\begin{proof}
On the full grid, $\xi\le3h/U=o(1)$ and $\eta=o(1)$. Fix a seed as in Lemma~\ref{seed} and a witness for each point in a subset of density $1-o(1)$. Call these points determined. Set $s_0=c^{h-1}$. The choice of $U$ gives
\begin{equation}\label{batch-size}
 \log(w_h H^{s_0})=O_h\bigl((\log(2H))^h\bigr)
 =O_h(\sqrt{\log k})=o(\log q).
\end{equation}

We claim there is a single listed assignment $\mu$ on the seed such that for \emph{every} set $R$ of at most $2qw_h$ remaining lines, $\mu$ extends to a legal listed choice on $S_0\cup R$. The extension can depend on $R$. Otherwise, for each of the at most $H^{s_0}$ seed assignments take one set on which it fails. All these sets together with the seed contain at most
\[
 s_0+2qw_h H^{s_0}\le 2q^2=T
\]
lines by \eqref{batch-size}. A legal choice on their union exists by \eqref{local}. Restricting it to the seed and the failing set for its own seed assignment contradicts the choice of that set.

Call such a pair $(S_0,\mu)$ good. We describe the search without assuming that we can recognize a good pair. Enumerate all seeds of at most $s_0$ remaining lines and all assignments to them from their lists. Use fixed orders throughout the search.

For each candidate $(S_0,\mu)$ and each grid point $x$, examine the sets of at most $w_h$ remaining lines that contain $S_0$ and cover $x$. On each set enumerate the legal listed extensions of $\mu$. Mark $x$ at the first set $\mathcal W_x$ for which there is at least one extension and all extensions give the same value at $x$. Record this value. If no set qualifies, leave $x$ unmarked.

This test asks for unanimity only among legal extensions of the particular $\mu$ under consideration. For the good pair obtained above, every determined point passes the test on its witness. Indeed, goodness supplies an extension, and Lemma~\ref{seed} supplies uniqueness. The search may use a different set and may also mark additional points.

For each row $j$ choose the first affine line through $x_j$ with more than $q/2$ marked points. Use its first $d_0+1$ marked points to interpolate a label at $x_j$. If any line is missing or any label fails to name a column, skip the candidate. Otherwise check the resulting vertices directly and return them if they form a clique.

For the good pair, a suitable line exists even if $x_j$ is unmarked. The lines through $x_j$, with $x_j$ removed, partition the other $q^h-1$ points into sets of $q-1$ points. The marked fraction among these points tends to one. To verify the columns already chosen, fix any two rows. Let $J$ be the union of the sets $\mathcal W_x$ actually used at their interpolation points. Then
\[
 |J|\le 2(d_0+1)w_h\le 2qw_h .
\]
A single legal extension of $\mu$ to $J$ exists. Its restriction to each $\mathcal W_x$ is legal, so it realizes all the recorded values simultaneously. The local tests therefore certify the two interpolations and the adjacency of their proposals. Each row was decoded once, independently of its partner. The resulting vertices form a clique.

Computing the lists takes at most $m q^{hq}\poly(k)$ time. The searches over seeds, sets and their assignments cost $(mH)^{O(w_h)}\poly(k)=2^{o(k)}$, since $h$ is fixed and $w_h$ is polylogarithmic in $k$. This proves the lemma and completes Proposition~\ref{gap}.
\end{proof}

\section{The size of the diagram and the cost of conversion}\label{parameters}

We first choose the identifiers. Distinctness suffices for Lemma~\ref{scan}. A little redundancy lets us determine the size of the smallest OBDD for the resulting function, even if the diagram is allowed to change the order of the variables.

\subsection{Identifiers and variable orders}

\begin{lemma}\label{code}
For $w=64\ceil{\log(8M+1)}$ one can choose $C_1,\ldots,C_M\in\bits^w$ in time polynomial in $M$ so that the distance between any two distinct words lies strictly between $w/3$ and $2w/3$. Such a code has the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item A word made by taking each bit from either of two codewords can be a codeword only if it equals one of the two.
\item On any specified set of at least $w/2$ coordinates, at most three codewords have any given restriction.
\end{enumerate}
\end{lemma}

\begin{proof}
The Hamming distance from a fixed word to a uniform word is binomial with parameters $w$ and $1/2$. Hoeffding's inequality \cite{hoeffding} bounds the probability of a forbidden distance by $2\exp(-w/18)$. Since $2M\exp(-w/18)<1$, greedy enumeration always finds the next word, and $2^w$ is polynomial in $M$.

For (i), the distances from a mixed word to the two original words sum to the distance between them. A third codeword would make the sum greater than $2w/3$. For (ii), four words with the same restriction would have six pairwise distances summing to more than $2w$. Each of the at most $w/2$ remaining coordinates contributes at most four to the sum.
\end{proof}

To obtain a lower bound for every variable order, we cut the order in two. We will choose inputs for which the diagram must compare several independent indices across the cut. The code prevents the bits of two indices from combining into a third valid one.

\begin{proposition}\label{order}
In Proposition~\ref{gap}, divide the $m$ axis-parallel lines as evenly as possible among an even number $g$ of groups, keeping all markers of a line together. Suppose each group receives at least $T/2$ lines. With the identifiers of Lemma~\ref{code}, every exact OBDD for $F$ has $2^{\Omega_h(gw)}$ nodes, in any variable order. The scan of Lemma~\ref{scan} attains $2^{O_h(gw)}$ nodes.
\end{proposition}

\begin{proof}
Designate in each group one marker at the first position of one line. For any two groups there are at least
\[
 Q=\binom{q}{L}^{T(\ell-1)}
\]
terms active in exactly these two groups and at both designated markers. Fix $T/2$ lines in each group, including its designated line. On each of these $T$ lines leave the first symbol set empty and choose an arbitrary $L$-element set at every other position. The resulting boxes meet the budget and the pattern is forbidden. Two different choices change a complement in \eqref{pattern}, hence yield distinct terms even though none of the boxes contains a word. Since $L=q^{o(1)}$, we have
\[
 \log Q\ge T(\ell-1)L\log(q/L)=\Omega(TL\ell\log q).
\]
On the other hand, \eqref{counts} and Lemma~\ref{code} give $w=O_h(TL\ell\log q)$. Thus $\log Q=\Omega_h(w)$.

Fix a variable order. Move a cut along this order, one bit at a time, until $g/2$ designated registers have at least half their positions before the cut. Exactly $g/2$ have reached this threshold, since a bit belongs to at most one register. Each remaining designated register has more than half its positions after the cut. These counts refer to the order, regardless of which variables a computation tests.

Match the groups that have reached the threshold bijectively with the remaining groups. In pair $j$ call the groups early and late, respectively. Project a codeword onto the prefix positions of the early designated register and, separately, onto the suffix positions of the late designated register. Among the $Q$ indices for the pair choose a set $I_j$ on which both projections are individually injective. A greedy choice removes itself and at most two other indices for each projection by Lemma~\ref{code}(ii). Thus $|I_j|\ge Q/5$.

For $e\in I_j$ define an input on the two groups of pair $j$ by putting $C_e$ in \emph{every} register, including inactive ones, and choosing comparisons that satisfy $G_e$. Concatenating these assignments over pairs defines a full input $x(\alpha)$ for each tuple $\alpha\in\prod_j I_j$. Write $x(\alpha,\beta)$ for the prefix of $x(\alpha)$ followed by the suffix of $x(\beta)$ at the cut. Then
\begin{equation}\label{splice}
 F(x(\alpha,\beta))=1
 \quad\Longleftrightarrow\quad
 \alpha_j=\beta_j\ \text{for some }j .
\end{equation}
An equal pair retains its entire satisfying input. Conversely, if $G_e$ holds, choose an active register in some pair $j$. Its value is a mixture of $C_{\alpha_j}$ and $C_{\beta_j}$, so Lemma~\ref{code}(i) gives $e\in\{\alpha_j,\beta_j\}$. Identifiers are unique across the entire family, so $e$ is one of the terms chosen for this very pair. In particular both designated registers of pair $j$ are active for $e$. The early projection forces $e=\alpha_j$ and the late projection forces $e=\beta_j$.

Two distinct prefix tuples give different functions of the unread bits. Choose a suffix tuple matching the first tuple at a position where they differ and avoiding the second tuple everywhere, possible since $|I_j|\ge2$. By \eqref{splice} the two answers differ. Given a prefix assignment, follow the diagram up to the first node testing a suffix variable or up to a terminal, whichever comes first. The function of the suffix depends only on this node. This remains true when the diagram skips variables or terminates early. Thus there are at least $(Q/5)^{g/2}$ nodes. The factor $n$ in Lemma~\ref{scan} is absorbed since $n=\poly(k)$ and $w=\Omega(\log k)$, the latter also following from the $Q$ patterns.
\end{proof}

\subsection{Balancing width and memory}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(i)} and \textup{(ii)}]
Choose a rational $\rho$ with $1-a<\rho<b$. Fix $h\ge12$ large enough that
\begin{equation}\label{exponents}
 1-\rho+5/h<a,\qquad 8/h<a,\qquad \rho+4/h<b.
\end{equation}
Use Proposition~\ref{gap}, Lemma~\ref{code} and the groups of Proposition~\ref{order} with
\[
 g=2\ceil{q^{\rho h}/2},\qquad D=2P,\qquad s=2^D.
\]
Here $m/g=\Theta_h(q^{h(1-\rho)-1})$ exceeds $T$ eventually by \eqref{exponents}. Thus $B=\ell q\ceil{m/g}=O_h(k^{1-\rho+1/h})$ bounds the group size. We have $D=\Theta_h(k)$ and $r,w=O_h(k^{4/h})$. Equations \eqref{gates} and \eqref{sizes} give
\begin{align*}
 n&=O_h(k^{2-\rho+2/h}+k^{1+5/h})=o(D^{1+a}),\\
 W&=O_h(k^{1-\rho+5/h}+k^{8/h})=o(D^a),\\
 gw&=O_h(k^{\rho+4/h})=o(D^b).
\end{align*}
Lemma~\ref{scan} produces the promised diagram in $2^{o(k)}$ time. Both prescribed errors are at most $2^{-W-3}$ for large $k$.

A clique gives an exact tree with logarithmic leaf count bounded by
\[
 P+gw+g\log(W+1)=P+o(P)\le D
\]
by Lemma~\ref{comp}. Conversely, any tree with the prescribed error and $S\le 2^{3PU}$ leaves yields a cover of size at most $3PU$ by Lemma~\ref{path}, and hence a clique by Lemma~\ref{recover}. This gap in tree size holds independently of any running-time hypothesis.

Run the learner with its clock, answering adaptive queries from the diagram. Reject a timeout, a malformed result or a tree exceeding the size threshold. Look for a short path yielding a cover, run the decoder if one is found, and accept only a directly verified clique. Reject if any step fails.

In case (i) the learner's running time is $2^{O(k)}$. In case (ii) a putative $2^{o(D\log D)}$ bound gives $2^{o(k\log k)}$. In both cases $\log S=o(k\log k)$ whenever a tree is written. Since $U/\log k\to\infty$, the size test never discards a successful result for large $k$. The simulation and extraction incur only polynomial overhead in the explicit sizes, in addition to $2^{o(k)}$ for the construction and decoding. Exhaustive search handles the finitely many smaller $k$.

On a yes-instance the guarantee applies and a clique is found with probability at least $2/3$. On a no-instance even arbitrary behavior of the learner cannot produce a verified clique. This proves (i), and in case (ii) contradicts \rg.
\end{proof}

The restriction on $a+b$ can be located precisely in this construction. By \eqref{tradeoff}, $P\le\tau\le gW$. With the code and grouping of Proposition~\ref{order}, we have $\log N=\Omega_h(gw)$ for every exact diagram. Hence $W\log N=\Omega_h(Pw)$. Since $w\to\infty$ and $D=2P$, one cannot simultaneously impose $W\le D^a$ and $\log N\le D^b$ here when $a+b\le1$. This obstruction depends on the stated grouping, the code and the width bound used in the extraction. It gives no general threshold for proper learning.

\section{Searching over partial assignments}\label{fit}

A partial assignment on the path to a node records the answers above it. Their order is irrelevant to the subcube that reaches the node. Thus a dynamic program can reuse the result of a search even though it must eventually print a tree. Mehta and Raghavan \cite{mr} used this approach to construct an approximating tree from a representation such as a read-once branching program. We use the version with a prescribed table of prefixes from Wang \cite[Lemma~F.2]{wang}.

\subsection{Fitting with a prescribed table}

Let $\cP$ be a table of partial assignments of length at most $d$, including the empty assignment. Allow a split only at an assignment in $\cP$ of length less than $d$. A constant leaf is always available. Write $[\sigma]$ for the subcube specified by $\sigma$. For a leaf label $b$, use either the exact loss
\[
 L_b(\sigma)=\Pr[X\in[\sigma],\ f(X)\ne b]
\]
or the fraction of the entire labeled sample satisfying these two conditions. Normalization by the entire mass makes the two child losses additive.

For each $\sigma\in\cP$ and each budget $1\le l\le s$, store the minimum loss $R_l(\sigma)$ using at most $l$ leaves below $\sigma$. Write $\sigma i b$ for the extension by the answer $b$ on a free coordinate $i$. At an allowed split the recursion is
\begin{equation}\label{recursion}
 R_l(\sigma)=\min\left\{L_0(\sigma),L_1(\sigma),
 \min_{\substack{i\notin\dom\sigma\\1\le j<l}}
 \bigl(R_j(\sigma i0)+R_{l-j}(\sigma i1)\bigr)\right\}.
\end{equation}
Omit the inner minimum if there is no allowed split. For a child outside the table use the better constant at every budget. The recursion follows by conditioning on the root test and allocating the leaf budget. Processing longer assignments first and storing minimizing choices recovers an optimal tree at the empty assignment. Only the table and its one-step extensions are needed. The computation is polynomial in $|\cP|,n,s,d$ and the cost of computing leaf losses.

For an OBDD, compute the fraction of ones on $[\sigma]$ from the terminals upward. Follow the specified successor at a fixed bit and average the two successors at a free bit. The order ensures that the free bit is still uniform when reached. Multiplication by $2^{-|\dom\sigma|}$ gives $L_0(\sigma)$, and $L_1(\sigma)=2^{-|\dom\sigma|}-L_0(\sigma)$. All probabilities are dyadic with at most $n$ fractional bits. Summing over leaves evaluates the error of any proposed tree.

We can also compute $q_i(\sigma)$ for any requested pair $(\sigma,i)$. Fix the values of $\sigma$ other than $i$ and compare the restrictions $i=0,1$ on the same remaining input. This comparison gives \eqref{sense} even when $\sigma$ fixes $i$. In a pair of states advance the earlier variable in the common order, advancing both states with the same bit if the variables agree. Hold a terminal fixed until the other state reaches a terminal. Score disagreement there and average over the free bits as above. The computation visits at most $N^2$ pairs of states per request.

\subsection{Uniform samples and the full table}

For $0<\delta<1$, take an independent uniform labeled sample of size
\begin{equation}\label{sample}
 N_0=\left\lceil\frac{8}{\epsilon^2}
 \left(4s\ceil{\log(8(n+1))}+\ceil{\log(4/\delta)}\right)\right\rceil .
\end{equation}
For a full binary tree with $j$ leaves there are at most $4^{j-1}$ ordered shapes, $n^{j-1}$ choices of tests and $2^j$ leaf labelings. The natural logarithm of the total count through $s$ leaves is at most $4s\ln(8(n+1))$. For each tree the two-sided deviation probability at tolerance $\epsilon/4$ is at most $2\exp(-N_0\epsilon^2/8)$ by Hoeffding's inequality. Since $\ln x\le\ceil{\log x}$ for $x\ge1$, a union bound shows that, with probability at least $1-\delta/2$, all these trees have empirical and true errors within $\epsilon/4$ of one another. On this event the empirical minimizer in \eqref{recursion} has true error at most $\epsilon/2$ above that of any allowed tree.

Truncate an exact tree with at most $s$ leaves at depth $d=\ceil{\log(4s/\epsilon)}$, putting constants at the cuts. The original leaves deeper than $d$ have total mass at most $s2^{-d}\le\epsilon/4$. Thus it suffices that $\cP$ contain the assignments at all internal nodes of this truncation. Under this condition exact fitting incurs error at most $\epsilon/4$, and empirical fitting incurs error at most $3\epsilon/4$ on the stated event.

\begin{proof}[Proof of Theorem~\ref{main}\textup{(iii)}]
Use every partial assignment of length at most $d$. For both precisions $d=O(D)$, and \eqref{range} gives
\[
 |\cP|=\sum_{j=0}^{\min(n,d)}2^j\binom nj
 \le (1+2n)^{d+1}=2^{O(D\log D)}.
\]
Exact fitting with the diagram or empirical fitting with $\delta=1/3$ satisfies the claimed bounds.
\end{proof}

\section{Finding paths by conditional sensitivity}\label{positive}

Given $O(d)$ coordinates containing a path, we can list all possible subassignments in $3^{O(d)}$ time. We seek such sets by membership queries. Wang \cite[Appendix~H.2]{wang} uses the neighborhood of a sensitive edge to find ancestors of a test with limited recurrence. Here we sample sensitive coordinates repeatedly, keeping their observed values to guide the next sample.

For a nonempty assignment $\sigma$ of length $h$ define
\begin{equation}\label{cost}
 \cost_d(\sigma)=J(\sigma)+h\log^+(d/h),
 \qquad \log^+x=\max\{0,\log x\}.
\end{equation}
The first term charges more for coordinates that are rarely sensitive under the conditioning. The second accounts for selecting a small set of them from a longer list. In this section $h$ denotes an assignment length, unrelated to the grid dimension.

\begin{theorem}\label{budget}
Let $0<\epsilon,\delta<1$ and $d=\ceil{\log(4s/\epsilon)}$. Fix an integer $B\ge d$. Suppose $f$ admits a tree with at most $s$ leaves in which every internal node of depth less than $d$ has the following property. The coordinates tested above it are contained in a union of domains of nonempty assignments $\sigma_j$ satisfying
\begin{equation}\label{covercost}
 \sum_j\cost_d(\sigma_j)\le B.
\end{equation}
The empty union is allowed. Given $B$, a learner uses nonadaptive membership queries and time
\[
 2^{O(B)}\poly(n,s,1/\epsilon,\log(1/\delta))
\]
to return a tree with at most $s$ leaves and error at most $\epsilon$ with probability at least $1-\delta$.
\end{theorem}

\subsection{Recovering a single domain}

Let $\Sens(x)=\{i:f(x)\ne f(x^{\oplus i})\}$. Every sensitive coordinate is tested on the path followed by $x$, since changing an untested bit would leave that path unchanged.

\begin{lemma}\label{trial}
Suppose $f$ has a tree with at most $s\le2^d$ leaves. For integers $1\le h\le l$ and $h\le n$, there is a trial depending only on $h,l,d$ and oracle access to $f$. For any particular $\sigma$ of length $h$ with $J(\sigma)\le l$, it returns $\dom\sigma$ with probability at least
\begin{equation}\label{trial-prob}
 2^{-4J(\sigma)-6l-h\log^+(d/h)-h}.
\end{equation}
It uses $O(h2^h(n+1))$ nonadaptive queries and time $2^{O(h)}\poly(n,l,d)$.
\end{lemma}

\begin{proof}
First allow conditional sampling. Set $K=4\max(d,l)$ and start with $C=\varnothing$. Write $m=h-|\dom C|$. If $m=0$, return $\dom C$. Otherwise perform the following step.
\begin{enumerate}[nosep]
\item Sample $X$ uniformly from $[C]$. Compute $\Sens(X)$ using $n+1$ queries. Abort the trial if $|\Sens(X)|>K$.
\item Mark each sensitive bit outside $\dom C$ independently with probability $\lambda=2^{-\ceil{\log(2K/m)}}$. Abort if none or more than $m$ are marked.
\item Adjoin the marked coordinates with their values in $X$ to $C$ and recompute $m$ before repeating.
\end{enumerate}
There are at most $h$ steps. The trial knows neither the desired coordinates nor the numbers $q_i(\sigma)$.

Fix $\sigma$ for the analysis. Whenever $C\subseteq\sigma$ as assignments, write $R=\dom\sigma\setminus\dom C$, so $m=|R|$. For $Z\subseteq R$ put
\[
 V(Z)=\sum_{i\in Z}\frac{1}{q_i(\sigma)},\qquad
 \Phi(m)=\sum_{j=1}^{m}\log(4K/j).
\]
The choice of weights has a useful consequence. Conditional on $X\in[\sigma]$, each remaining coordinate contributes exactly one in expectation to $V(R\cap\Sens(X))$, however small its probability of appearing.

We claim that the probability of reaching $C=\sigma$ from the present state is at least
\begin{equation}\label{induction}
 2^{-4V(R)-\Phi(m)}.
\end{equation}
This is one when $m=0$. For $m\ge1$, the next center, uniform on $[C]$, belongs to $[\sigma]$ with probability $2^{-m}$. In the rest of this induction step all expectations over $X$ are for the uniform distribution on $[\sigma]$. Set $Z=R\cap\Sens(X)$, replacing it by $\varnothing$ if $|\Sens(X)|>K$, and let $Y=V(Z)$. With $D_*=\max(d,l)$, the conditional probability of a path longer than $K$ is at most
\[
 s2^{h-K}\le 2^{-2D_*},
\]
by the leaf mass bound and $\Pr[X\in[\sigma]]=2^{-h}$ for uniform $X$ on the full cube. Since $V(R)\le l$, truncation therefore leaves
\begin{equation}\label{gain}
 \E Y\ge m-l2^{-2D_*}\ge 3m/4 .
\end{equation}

When $Z\ne\varnothing$ and $z=|Z|$, the probability of marking precisely $Z$ is at least
\begin{equation}\label{mark}
 \lambda^z(1-\lambda)^K\ge 2^{-m}\left(\frac{m}{4K}\right)^z,
\end{equation}
since $m/(4K)<\lambda\le m/(2K)$ and $\log(1-\lambda)\ge-2\lambda$ for $0\le\lambda\le1/2$. On this event, $V(R)$ decreases by $Y$ and
\[
 \Phi(m)-\Phi(m-z)\ge z\log(4K/m).
\]
Thus the change in $\Phi$ cancels the last factor in \eqref{mark}. Combining the initial probability $2^{-m}$, \eqref{mark} and the induction hypothesis for the smaller remainder gives the lower bound
\[
 2^{-4V(R)-\Phi(m)}\,2^{-2m}
 \E\bigl[\one_{\{Y>0\}}2^{4Y}\bigr].
\]
By Jensen's inequality and \eqref{gain}, the expectation is at least
$2^{4\E Y}-1\ge2^{3m}-1\ge2^{2m}$. This proves \eqref{induction}.

At the initial state $V(R)=J(\sigma)$. Using $h!\ge(h/\mathrm e)^h$ gives
\begin{align*}
 \Phi(h)&\le h\log(16\mathrm e D_*/h)\\
 &\le h\log(16\mathrm e l/h)+h\log^+(d/h)
 \le 6l+h\log^+(d/h).
\end{align*}
For the last inequality, $x\log(16\mathrm e l/x)$ is increasing for $0<x\le l$ and $\log(16\mathrm e)<6$.

Finally, prepare $h$ independent batches of $2^h$ uniform centers, one batch for each possible step. Query all centers and all their one-bit neighbors in advance. At a step take the first center of its batch extending $C$, aborting if none does. Conditional on the history of earlier batches the current batch succeeds with probability at least $1-(1-2^{-h})^{2^h}>1/2$. On success the first such center is uniform on $[C]$. Every successful trajectory of the conditional procedure thus retains at least $2^{-h}$ of its probability. This gives \eqref{trial-prob} and the stated bounds.
\end{proof}

\subsection{Assembling the table}

\begin{proof}[Proof of Theorem~\ref{budget}]
Fix a witnessing tree and, for each required internal node, one family satisfying \eqref{covercost}. Neither the tree nor the families are given to the algorithm. For each assignment in one such family set $h_j=|\dom\sigma_j|$ and $l_j=\ceil{J(\sigma_j)}$. Since $J(\sigma_j)\ge h_j\ge1$,
\[
 \sum_j h_j\le B,\qquad \sum_j l_j\le2B.
\]
Enumerate all finite sequences of integer pairs $(h_j,l_j)$ with $1\le h_j\le\min(l_j,n)$ and $\sum_j l_j\le2B$. There are $2^{O(B)}$ sequences. Indeed, the $l_j$ form a composition of an integer at most $2B$, and there are at most $\prod_j l_j\le2^{2B}$ length choices for each composition.

One run for a sequence consists of independent trials of Lemma~\ref{trial}, one per pair. When all return a domain, insert into $\cP$ every partial assignment of length at most $d$ supported on their union. Include the empty assignment. For the sequence belonging to a given node, the probability of finding all its prescribed domains in one run is at least $2^{-17B}$. In fact the sum of the exponents in \eqref{trial-prob} with signs reversed is bounded by
\[
 4\sum_j\cost_d(\sigma_j)+6\sum_j l_j+\sum_j h_j\le17B .
\]
On this event the actual path assignment enters the table, whatever the signs used to discover its domains.

Use $2^{17B}\ceil{\log(2s/\delta)}$ independent runs per sequence. The probability of missing the prescribed domains of any fixed node is at most $\exp(-\ceil{\log(2s/\delta)})\le\delta/(2s)$. A union bound over at most $s$ nodes gives the desired table with probability at least $1-\delta/2$. Each run inserts at most $3^{2B}$ assignments.

Before examining any answers, prepare and query every batch of every trial in every run, including batches that an early failure will leave unused. Query the independent sample \eqref{sample} at the same time. The history guides our choice among centers whose labels and neighbors are already known. The table and all queries fit the stated time bound. Empirical fitting as in Section~\ref{fit} now gives the required error, leaf budget and confidence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{positive-thm}]
Discard empty domains. For $h\ge1$ one has $h\log^+(d/h)\le d$, since $\log x\le x$ for $x\ge1$. Thus each of the at most $p$ assignments costs at most $L+d\le2L$. Apply Theorem~\ref{budget} with $B=2pL$.
\end{proof}

\subsection{Two domains can be necessary}

\begin{proposition}\label{two-domains}
Let $m\ge3$ and $f=\bigvee_{i=1}^m(x_i\wedge y_i)$. For any leaf budget $s$ admitting an exact tree for $f$ and any $0<\epsilon<1$, the hypothesis of Theorem~\ref{positive-thm} holds with $p=2$ and $L=\max(d,2m)$. It fails with $p=1$ for every finite $L$.
\end{proposition}

\begin{proof}
The assignments fixing all $x_i=0$ and all $y_i=0$, respectively, each have $J=2m$ and together cover every coordinate. If an assignment of finite $J$ fixes both bits of a pair, both must be one for each to have positive sensitivity. This makes every bit in every other pair insensitive. Thus no such domain contains two complete pairs.

It remains to show that every tree encounters two complete pairs before the depth cutoff. Consider the $2^m$ inputs with exactly one zero in each pair. A zero leaf must fix a zero in every pair, so it can contain at most one of these inputs. Hence $s\ge2^m$ and $d\ge m+3$.

In any exact tree, answer the first test in each pair by one and the second by zero. Until all $2m$ bits have been tested, the path has a negative completion obtained by setting all free bits to zero. Making an unfinished pair all ones gives a positive completion. Thus at depth $m+2<2m$ there is still an internal node. Its path has completed at least two pairs, and $m+2<d$.
\end{proof}

\subsection{Repeated tests on different paths}

Consider a register of $j=\ceil{\log(4m)}$ bits, initially zero. At time $t=1,\ldots,m$, read $x_{t,z}$ where $z$ is the current register, drop the oldest register bit and append the answer. After the last update output a separate data bit $y_z$. All input bits with distinct indices are distinct coordinates. Expanding this computation gives $s=2^{m+1}$ leaves. For $m\ge j$, each fixed $y_z$ is tested at $2^{m-j}$ different nodes.

Take the actual assignment $\sigma$ on a path to any internal node. It fixes only routing bits. To estimate $q_i(\sigma)$ for a test already made, condition further on all $m$ original routing answers. Generate an independent sequence of fair bits in advance. Flip the chosen test and follow the altered route. Until the states meet, each altered test uses a fresh coordinate outside the original route, by the time index and the difference of the states. Supply its answer from the next bit of the sequence.

The flipped bit persists until $j$ further updates. At any fixed step $u\ge j$ after the flip, a first meeting requires the last $j$ independent bits to match the original answers. With the original route fixed, the match in the preassigned sequence has probability $2^{-j}$ before conditioning on whether the routes have met earlier. A union bound gives a meeting probability of at most $m2^{-j}\le1/4$. Distinct final states select independent data bits. Hence $q_i(\sigma)\ge(3/4)(1/2)=3/8$ after averaging over the original routes. Theorem~\ref{positive-thm} applies with $p=1$ and $L=\max(d,\ceil{8m/3})$.

\subsection{A limitation of the path condition}

Let $f$ be the OR of $m$ disjoint ANDs of $m$ bits each. Testing the blocks in sequence and stopping each block at its first zero gives a tree with at most $s=(m+1)^m$ leaves. Fix $\epsilon=1/4$, so $d=\Theta(m\log m)$. Every exact tree within this budget has a zero leaf of depth at most $d$ for large $m$. Indeed, the mass of deeper leaves is at most $1/16$ and $\Pr[f(X)=1]\le m2^{-m}$. The path to a zero leaf must fix a zero in every block, since an untouched or still viable block could be completed by ones. The path to its parent consequently meets at least $m-1$ blocks.

Suppose \eqref{covercost} holds there with $B=O(d)$. If a domain meets a block at coordinate $i$, sensitivity at $i$ requires all other bits of that block to be one. If $r$ of them remain free under the corresponding assignment, then $1/B\le q_i(\sigma)\le2^{-r}$. Thus that assignment fixes at least $m-\log B$ coordinates in the block. Summing over the domains, even allowing overlap, gives
\[
 B\ge\sum_j J(\sigma_j)\ge\sum_j|\dom\sigma_j|
 \ge (m-1)(m-\log B).
\]
This contradicts $B=O(m\log m)$. The constant zero tree already approximates this function at the stated error for large $m$. Thus a small value of \eqref{covercost} is sufficient for the search and is unnecessary for approximation.

\section{Scope of the bounds}\label{scope}

In the reduction one short zero path suffices to recover a clique. The factor $2^W$ in \eqref{zero-mass} enters when we bound the mass of leaves on which a term survives. Exact knowledge of each subcube probability does not remove this dependence on the required accuracy. Indeed, by \eqref{gates} and Lemma~\ref{code} the constant zero tree has error at most
\[
 M2^{-w}\le M(8M+1)^{-64}\longrightarrow0,
\]
since there is at least one forbidden pattern per line. These functions therefore admit a one-leaf approximation at every fixed positive error for large $k$.

The role of the complexity assumption is separate. An unconditional exclusion of polynomial-time proper learning in the general membership-query model would imply $\mathrm P\ne\mathrm{NP}$. Indeed, given the sample \eqref{sample} and $s$ in unary, existence of a consistent tree with at most $s$ leaves and a specified encoding prefix is in $\mathrm{NP}$. A tree has a polynomial-length encoding and the sample can be checked directly. If $\mathrm P=\mathrm{NP}$, successive prefix decisions recover a consistent tree in polynomial time. The same uniform error bound then applies, using only random examples.

\newpage
\paragraph{Finite checks.}
The accompanying \texttt{anc/check\_tree\_gadget.py} enumerates the five group shapes on four markers, all families of one to three indexed nonempty active sets and all input assignments for two-bit identifiers. It checks the charging rule, nomination by every cover, uniqueness after each marker and agreement of the scan with direct term evaluation. Separately it checks both conclusions of Lemma~\ref{code} on the eight length-eight Walsh words. For two singleton groups with one term per Walsh word it tests the splice identity \eqref{splice} and distinctness of the residual functions over all $6{,}510$ choices of four prefix positions in the early register and fewer than four in the late register. The two-bit identifiers suffice for the logical checks. The probability bounds and the asymptotic claims about diagrams and clique recovery follow from the proofs above.

\end{document}